\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Identifying additive feedback equations with correlated Gaussian noise},
  pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\pa}{\operatorname{pa}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Law}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\cN}{\mathcal N}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\Tr}[1]{\widetilde{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\setlist[enumerate]{label=\textup{(\roman*)},topsep=3pt,itemsep=2pt}
\title{Identifying additive feedback equations\\ with correlated Gaussian noise}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We observe one equilibrium distribution of an additive feedback
system with jointly Gaussian errors, bounded continuous slopes, and a
Jacobian determinant bounded away from zero. Allowing cycles and arbitrary
positive definite error covariances, we prove that every observationally
equivalent system differs by a constant invertible linear transformation
of the residuals. Among systems whose active outgoing functions at each
variable are linearly independent modulo affine functions, the passive
law determines the graph and leaves one free coefficient per nested
arrow (whose tail's parents all point to its head). Two such systems
with the same passive law agree at every setting of a common admissible
target exactly when the residual transformation between them has zero
entries on nested arrows from targeted to free variables. Given the passive
law and a common admissible \(p\)-variable target, \(p\) coordinate shifts
from the zero-noise equilibrium suffice to test all settings. Preselecting settings
costs \(p+1\) in the worst case. Under prescribed covariance zeros,
uniform identification requires splitting only nested arrows on allowed
pairs. Every acyclic directed cut-cover problem arises within a single
strongly connected system. Without universal admissibility, one passive
law on \(2d\) variables exhibits every minimum experiment count from
\(1\) to \(d\). We also characterize recovery from randomized trials
alone. For linear systems with known unit noise, recovery requires
distinct target codes and at least one free appearance per variable.
These conditions suffice, giving the minimum \(\lceil\log_2(n+1)\rceil\)
for \(n\ge2\).
\end{abstract}

\section{What can an equilibrium reveal?}\label{sec:question}

Consider two quantities observed after they have adjusted to each other,
\[
 X=f(Y)+E_1,\qquad Y=g(X)+E_2 .
\]
The errors may be correlated. If both responses are nonlinear, a single
joint law can determine the two functions and the error covariance.
Make just the return response affine, say \(g(x)=mx+d\), and this
conclusion changes. Add \(h\) times the second residual to \(1+hm\)
times the first. The first residual becomes
\[
 X-\bigl[(1+hm)f(Y)-h(Y-d)\bigr].
\]
Transforming the errors in the same way leaves every observed pair
unchanged. As \(h\) varies, the effect of setting \(Y\) can range over
almost the entire real line even when the shape of \(f\) is unmistakably
nonlinear. Theorem~\ref{thm:pair} gives the exact alternatives.

There is a related problem in many variables. A directed ring with
nonlinear responses is identifiable among curved systems even with
unknown error covariance. Adding a direct dependence can introduce
a free parameter. If \(U\) has parents \(A,B\) and \(V\) has parents
\(A,B,U\), then any multiple of the residual for \(U\) may be added to
the residual for \(V\) without introducing a new argument. We call
\(U\to V\) a \emph{nested arrow}. When both systems satisfy
the curvature condition below, these row operations account for the
entire ambiguity.

The difficult step is to exclude nonlinear changes of the residuals.
Rotating a standard bivariate normal by an angle depending on its
radius preserves its law. Related obstructions occur in simultaneous
equations~\cite[Sections 3.1 and 4.1]{benkard}. In an additive system each
Jacobian column depends on a single argument. This separates a determinant
average into independent column averages. We use large boxes to recover
a common quadratic form, then reduce the remaining freedom to scalar
differential equations. No derivative limit at infinity is required.

\subsection*{Previous work}

Mooij, Janzing, Heskes and Sch\"olkopf~\cite[Theorem 1]{mooij}
study two variables with independent Gaussian errors. Their theorem
concerns equality of the active graphs, with affine and differential-equation
alternatives. They ask about more variables just before Section 3.1.
Nagase and Kano~\cite[Theorem 1 and Section 4]{nagase} allow correlated
errors and discuss recovery of the parameters themselves.
We show which functions can differ and exclude a change between a cyclic
and an acyclic graph in the non-affine case under our assumptions.
This conclusion concerns equality of the two laws. It makes no assertion
about local solutions of the earlier differential equations.

For acyclic systems, nonlinearity already gives strong identification
results~\cite[Corollary 31]{peters}, \cite[Lemma 1]{cam}.
The closest antecedent to our structural theorem is
Rothenh\"ausler, Ernest and B\"uhlmann~\cite[Theorem 2.3]{roth}.
They classify the standardized residuals of partially linear acyclic
models with independent Gaussian errors by constant rotations.
Li, Shen and Pan~\cite[Theorem 1]{li} give a generic acyclic result
under sublinear growth and confounding. For other assumptions on
hidden variables in additive models see Pham, Maeda and Shimizu~\cite{pham}.

For cyclic linear models, Lacerda et al.~\cite{lacerda} exploit
non-Gaussianity via independent component analysis. Rothenh\"ausler et
al.~\cite{backshift} identify cyclic systems with latent variables from
unknown shift interventions across environments. Consider a fixed simple
directed cycle of length at least three with independent Gaussian errors
of unknown positive variances. Drton, Foygel and Sullivant~\cite[Lemma 9]{dfs}
show that at most two choices of edge weights and error variances give
the same observational covariance, with exactly two for generic parameters.
Boushehrian, Salehkaleybar and Kiyavash~\cite[Theorem 4 and Appendix D]{boushehrian}
fix nonzero edge weights and find infinitely many rival weight vectors when
the product of the absolute weights differs from one. Both sets of error
variances and hence the common observational covariance may depend on
the rival.

Simultaneous equations pose a related identification problem
\cite{matzkin,berry}. Duffy and Mavroeidis~\cite[Theorem 2.2]{duffy}
obtain an orthogonal ambiguity with a surjective, almost everywhere
full-rank shift from observed predetermined variables. Zhou, He and
Ni~\cite[Theorems 1--3]{zhou} use heterogeneous observational data.
Kivva et al.~\cite[Theorem D.3]{kivva} prove an affine identification
result for invertible piecewise affine maps of Gaussian mixtures.
Here we use one static law and exploit additivity in the observed
coordinates.

For the semantics of feedback and interventions see
Bongers et al.~\cite{bongers}. The graphical criterion
in~\cite[Theorem 2.1]{peng} considers effects under much broader
mechanisms and full experimental kernels. Its necessity constructions
are free to vary those mechanisms. Our competitors obey specified
functional and distributional restrictions. Other work studies
graphical information from interventions using conditional independence
or smooth optimization~\cite{mokh,sethu,scout}. Ni~\cite[Sections 7--8]{ni}
surveys cyclic identification. We compare the design results with
separating systems and directed cut covers in
Sections~\ref{sec:partial} and~\ref{sec:linear}. Section~\ref{sec:random}
examines what must be observed if no passive law is supplied.

In this paper we give a self-contained global residual-rigidity proof
requiring no one-sided slope limit at infinity, establish sharp
finite-setting versions of the intervention test, and characterize how
target admissibility alters experiment counts within a single
passive-law equivalence class. We further derive the directed splitting
criterion for partially specified covariance zeros, its necessity at
every diagonal covariance, an exact realization of acyclic directed
cut-cover instances within a single strongly connected system, and
complete identifiability criteria for randomized trials without passive
data.

\section{Equations and observational equivalence}\label{sec:model}

Let \(V\) be a finite nonempty set of labelled variables, \(n=|V|\).
The equations, residual map and noise law are
\begin{equation}\label{eq:model}
 X_v=b_v+\sum_{u\ne v}g_{vu}(X_u)+E_v,\qquad
 y(x)=x-b-g(x),\qquad E\sim\cN(0,\Omega),\quad \Omega\succ0 ,
\end{equation}
where \(g_v(x)=\sum_{u\ne v}g_{vu}(x_u)\).
Each \(g_{vu}\colon\R\to\R\) is \(C^1\), has bounded derivative and
satisfies \(g_{vu}(0)=0\). The intercept \(b\) carries all constants.
Throughout we assume
\begin{equation}\label{eq:gap}
 \inf_{x\in\R^n} |\det Dy(x)|>0 .
\end{equation}
These conditions give a unique equilibrium \(X=y^{-1}(E)\) for every
error vector by Lemma~\ref{lem:secants}. The equilibrium need not be
the limit of iterating the reactions. We call \(\Law(X)\) the
\emph{passive law}. Competitors have the same labels, with their own
functions, intercepts, bounds and positive definite covariance.

The graph has an arrow \(u\to v\) exactly when \(g_{vu}\) is nonzero as
a function. Write \(\pa(v)\) and \(\ch(v)\) for the parents and children.
No variable is its own parent.

\begin{theorem}[Residual equivalence]\label{thm:mixtures}
Two systems have the same passive law if and only if there is an
invertible constant matrix \(Q\) with
\begin{equation}\label{eq:mixture}
 \Tr y(x)=Qy(x)\quad\text{for every }x,\qquad
 \Tr\Omega=Q\Omega Q\trans .
\end{equation}
Such a \(Q\) is unique.
\end{theorem}

One can check which \(Q\)'s give legal equations before specifying any
competitor. Let \(e_u\) be the coordinate vectors and write
\[
 y=-b+\sum_u y_u(x_u),\qquad
 y_u(t)=t e_u-\sum_{v\ne u}g_{vu}(t)e_v .
\]
Here \(y_u\) denotes a vector contribution. We use brackets, as in
\([y(x)]_u\), for scalar components. For invertible \(Q\) the sole
condition on the residuals is
\[
 (Q_{v\cdot}-e_v\trans)y_v'(t)=0\qquad(v\in V,\ t\in\R).
\]
Indeed, the dependence of the new row \(v\) on \(x_v\) must have unit
slope. The other terms are already additive, their values at zero fix
the intercept, and the determinant bound survives multiplication by
a nonsingular constant. The covariance is then forced by
\eqref{eq:mixture}.

We call a system \emph{curved} if for each \(u\) the functions
\((g_{vu})_{v\in\ch(u)}\) are linearly independent modulo affine
functions. That is, if their linear combination is affine, then all
its coefficients vanish. For a single outgoing arrow this just means
a nonlinear response. Define the strict partial order
\begin{equation}\label{eq:nested}
 u\prec v\quad\Longleftrightarrow\quad
 u\in\pa(v)\quad\text{and}\quad \pa(u)\subseteq\pa(v).
\end{equation}
Transitivity follows by inclusion, and every step strictly increases
the number of parents.

\begin{theorem}[Nested arrows]\label{thm:nested}
Fix a curved system. Every competitor with the same passive law that
is curved or introduces no new arrows is itself curved and has the
same graph. These competitors correspond bijectively by
\eqref{eq:mixture} to the matrices
\begin{equation}\label{eq:rows}
 Q=I+N,\qquad N_{vu}=0\quad\text{unless }u\prec v .
\end{equation}
The entries on nested arrows range freely and independently over
\(\R\). Thus the passive law identifies a curved system among curved
systems exactly when no arrow is nested. Among curved systems with
diagonal error covariance, the passive law always identifies the system.
\end{theorem}

For instance, on a directed ring of length at least two, each node's
sole parent has a parent that the node lacks. Nonlinear responses
therefore suffice for identification among curved competitors.
Recovering \(\Omega\) determines
the joint Gaussian errors in distribution. A decomposition of those
errors into latent common causes could still be nonunique.

\section{Why the transformation is linear}\label{sec:rigidity}

\begin{lemma}[Column averages]\label{lem:secants}
The residual map is a bi-Lipschitz \(C^1\) diffeomorphism onto \(\R^n\).
The determinant bound and sign in \eqref{eq:gap} persist if we average
any subset of the columns of \(Dy\), independently over bounded
intervals of their respective arguments.
\end{lemma}

\begin{proof}
The determinant has constant sign by continuity. A column of \(Dy\)
depends on only one variable, so the determinant of averaged columns
equals the product-measure average of the determinant by multilinearity.
Unaveraged columns correspond to point masses. The resulting matrices
and their inverses are uniformly bounded by the slope bound and the
cofactor formula. Average each column between \(x_u\) and \(x'_u\),
using a point mass if equal. The resulting \(B\) satisfies
\(y(x)-y(x')=B(x-x')\). These bounds give injectivity and a Lipschitz
inverse on the image. The image is closed by completeness and open by
the inverse function theorem. Hence it is all of \(\R^n\).
\end{proof}

\subsection{A common quadratic form}

Assume the passive laws agree, and use tildes for the second system.
Write \(K=\Omega^{-1}\). Change of variables gives positive continuous
densities, so their equality holds everywhere and
\begin{equation}\label{eq:log}
 y\trans K y-\Tr y\trans\Tr K\Tr y
     =2\log\frac{|\det Dy|}{|\det D\Tr y|}+\text{constant}.
\end{equation}
In particular the left side is bounded on \(\R^n\).

Take a sequence \(T_j\to+\infty\) on which \(y_u(T_j)/T_j\to A_u\)
and \(\Tr y_u(T_j)/T_j\to\Tr A_u\) for every \(u\). Bounded slopes
ensure such a sequence. The matrices \(A,\Tr A\) of limit columns are
invertible by Lemma~\ref{lem:secants}, as these ratios are averages
of derivatives on \([0,T_j]\). The corresponding determinant bounds
and signs also hold with any one limit column replaced by its derivative
column at any fixed argument.

For \(u\ne v\), take the mixed difference in \eqref{eq:log} between
\(0,t\) in coordinate \(u\) and \(0,T_j\) in coordinate \(v\), all
other arguments zero. Only cross terms survive. Dividing by \(2T_j\)
and passing to the limit gives
\begin{equation}\label{eq:cross}
 A_v\trans K y_u(t)=\Tr A_v\trans\Tr K\Tr y_u(t).
\end{equation}
Next let \(t=T_j\) here and divide by \(T_j\). Together with
\eqref{eq:log} at \(T_j e_v\) divided by \(T_j^2\), this gives
\[
 M=A\trans K A=\Tr A\trans\Tr K\Tr A\succ0 .
\]
Put \(w=A\trans K y\), \(\Tr w=\Tr A\trans\Tr K\Tr y\) and
\(H=M^{-1}\). By \eqref{eq:cross},
\(\Tr w-w=\rho=(\rho_i(x_i))_{i\in V}\), including any constant
differences. Both transformed residuals have the same centered normal
law of covariance \(M\). Also \(\det Dw=\det A\det K\det Dy\) is
positive and bounded above and away from zero, and likewise for
\(\Tr w\). Applying the density identity again, we have exactly
\begin{equation}\label{eq:ratio}
 \Lambda(x):=\log\frac{\det D\Tr w(x)}{\det Dw(x)}
 =\rho\trans H w+\tfrac12\rho\trans H\rho .
\end{equation}
It remains to show that each of the one-variable differences vanishes.

\subsection{Decay of the scalar differences}

Write
\[
 Hw=A^{-1}y=d+\sum_i z_i(x_i),\quad
 d=-A^{-1}b,\qquad z_i(t)=A^{-1}y_i(t),\qquad n_i(t)=[z_i(t)]_i ,
\]
and \(z_{vi}(t)=[z_i(t)]_v\). Thus \(z_i(T_j)/T_j\to e_i\).
By Cramer's rule \(n_i'\) is the ratio of the determinant of \(A\)
with column \(i\) replaced by \(y_i'\) to \(\det A\). Hence \(n_i'\)
is bounded above and bounded below by a positive constant. Applying
this to the second system gives the same bounds, with possibly
different constants, for \((n_i+H_{ii}\rho_i)'\).

\begin{lemma}\label{lem:decay}
Each \(\rho_i(t)\) is \(O(1/|t|)\) at both ends of the real line.
For each \(v\) with \(\rho_v\) nonconstant, every \(z_{vi}\) with
\(i\ne v\) is bounded.
\end{lemma}

\begin{proof}
If \(\rho_i\) is constant, divide \eqref{eq:ratio} at \(T_j e_i\)
by \(T_j\) and pass to the limit to get \(\rho_i=0\). Write \(S\)
for the indices with nonconstant \(\rho_v\). For each \(v\in S\)
choose two fixed arguments at which the difference
\(\Delta\rho_v\) is nonzero. Take the mixed difference in
\eqref{eq:ratio} between those arguments and \(0,t\) at any
\(i\ne v\). Since \(\Lambda\) is bounded and \(z_i(0)=0\), we get
\[
 (\Delta\rho_v) z_{vi}(t)+
 (\rho_i(t)-\rho_i(0))(\Delta z_{iv}+H_{iv}\Delta\rho_v)=O(1).
\]
Consequently \(|z_{vi}(t)|\le C(1+|\rho_i(t)|)\).

At \(x=t e_i\), all terms of the right side of \eqref{eq:ratio}
other than \(\rho_i n_i+\tfrac12H_{ii}\rho_i^2\) are now bounded
by a constant times \(1+|\rho_i|\). In particular, rows outside
\(S\) contribute zero to \(\rho\trans H w\). Thus
\[
 |\rho_i(t)|\,|n_i(t)+\tfrac12H_{ii}\rho_i(t)|
 \le C'(1+|\rho_i(t)|).
\]
The second factor is the absolute value of an average of two functions
whose derivatives have positive lower bounds. It is at least
\(c|t|-C''\) for some \(c>0\). Absorbing the term proportional to
\(|\rho_i|\) proves the claimed decay and hence the boundedness of
the indicated cross terms.
\end{proof}

\subsection{Eliminating derivative oscillations}

Let
\[
 k_i(t)=A\trans K y_i'(t),\qquad
 \sigma_i(t)=\rho_i'(t),\qquad \tau_i(t)=(d_i+n_i(t))\rho_i(t).
\]
All three are bounded by the slope bounds and Lemma~\ref{lem:decay}.
Choose any limit triple \((k_i^*,\sigma_i^*,\tau_i^*)\) at \(+\infty\)
for each \(i\), independently along separate sequences. Set the
arguments \(x_i\) to the respective sequence values simultaneously.
In \eqref{eq:ratio}, the terms \(\rho_i z_{ij}\) with \(j\ne i\)
vanish in the limit by Lemma~\ref{lem:decay}, as do all constant
and quadratic contributions multiplied by the \(\rho_i\)'s.
With square brackets denoting a matrix assembled by columns we get
\begin{equation}\label{eq:limit}
 \det[k_i^*+\sigma_i^*e_i]_i
   =\exp\left(\sum_i\tau_i^*\right)\det[k_i^*]_i.
\end{equation}
Both determinants are strictly positive.

\begin{lemma}\label{lem:tails}
At \(+\infty\), each \(\tau_i\) has a limit, their limits sum
to zero, and every \(\sigma_i\) tends to zero.
\end{lemma}

\begin{proof}
A bounded \(C^1\) function \(h\) has a sequence tending to \(+\infty\)
along which it tends to its upper limit and \(h'\to0\). Indeed choose
\(s_j\to+\infty\) realizing the upper limit, and maximize
\(h(t)-(t-s_j)^2\) at \(t_j\). The distances \(|t_j-s_j|\)
are bounded, so \(t_j\to+\infty\), and
\[
 (t_j-s_j)^2\le h(t_j)-h(s_j)\longrightarrow0 .
\]
Thus \(h'(t_j)=2(t_j-s_j)\to0\). The same holds for the lower
limit by negating \(h\).

Use this for \(h=\tau_i\). Since
\(\tau_i'=(d_i+n_i)\sigma_i+n_i'\rho_i\), \(n_i\to+\infty\) and
\(n_i'\rho_i\to0\), both extreme limits occur in triples with
\(\sigma_i^*=0\), after taking subsequences. In \eqref{eq:limit}
choose all upper limits, then all lower limits. Each sum is zero,
and each upper limit dominates the corresponding lower one. They
must agree term by term.

It follows that the two determinants in \eqref{eq:limit} agree
for every selection of limit pairs \((k_i^*,\sigma_i^*)\). For each
\(i\), the pair \((M_{\cdot i},0)\) lies in the closed convex hull of
these limit pairs. Indeed it is the limit of the averages of
\((k_i,\sigma_i)\) over \([0,T_j]\), by integration. A linear functional
strictly separating it from the compact set of limit pairs would
eventually separate it by a uniform margin from the bounded curve
itself, contradicting these averages. The determinant identity is
linear in each pair separately. Replace every pair except that at
\(i\) by its average limit to obtain
\(\sigma_i^*\det M_{-i,-i}=0\), where the submatrix deletes row and
column \(i\). This principal minor is positive, with empty determinant
one. All limit values of the bounded function \(\sigma_i\) at
\(+\infty\) are therefore zero.
\end{proof}

\subsection{A scalar equation with two vanishing ends}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:mixtures}]
Suppose \(\rho_i\) is nonconstant. There are limit columns \(k_j^*\)
for \(j\ne i\) with positive \((i,i)\)-cofactor \(a\). Otherwise
the same convex hull argument applied to this cofactor would give
\(\det M_{-i,-i}\le0\). Choose sequences realizing these columns.
After passing to subsequences \(z_{ij}\) also have limits \(z_{ij}^*\)
along them, by Lemma~\ref{lem:decay}.

Leave \(x_i=t\) fixed while all other coordinates tend to \(+\infty\)
along these sequences. Let \(D(t)>0\) be the limiting determinant
of \(Dw\). By Lemma~\ref{lem:tails}, that of \(D\Tr w\) is
\(D(t)+a\rho_i'(t)\). In \eqref{eq:ratio} the other rows contribute
only the constant \(c=\sum_{j\ne i}\lim_{s\to+\infty}\tau_j(s)\).
Writing \(r=\rho_i\) gives
\[
 r'=\frac{D}{a}\bigl(\exp(c+rG)-1\bigr),\qquad
 G(t)=d_i+\sum_{j\ne i} z_{ij}^*+n_i(t)+\tfrac12 H_{ii}r(t).
\]
In particular \(G\) has the sign of \(t\) at both ends of the line.
Set
\[
 p(t)=\frac{D(t)}a\int_0^1\exp\{s(c+r(t)G(t))\}\,ds,\qquad
 U(t)=\exp\left\{-\int_0^t p(s)G(s)\,ds\right\}.
\]
Both are positive and \(U\) is bounded at both ends by the signs of
\(G\). Now \(r'=p(c+rG)\), so \((Ur)'=cUp\). Thus \(Ur\) is monotone
and tends to zero at both ends. It is identically zero, contradicting
the choice of \(i\).

Every constant difference was already shown to vanish. Consequently
\(w=\Tr w\), and \(Q=(\Tr A\trans\Tr K)^{-1}A\trans K\) gives
\(\Tr y=Qy\). Taking covariances gives \eqref{eq:mixture}. Surjectivity
of \(y\) proves uniqueness. Conversely, transform \(E\) to \(QE\)
in \eqref{eq:mixture}. The two systems then have identical solutions
for every error realization.
\end{proof}

\section{Reading off the remaining ambiguity}\label{sec:arrows}

\begin{proof}[Proof of Theorem~\ref{thm:nested}]
For each \(u\) let
\[
 S_u=\operatorname{span}\{y_u'(t):t\in\R\},\qquad
 L_u=\operatorname{span}\{e_v:v\in\{u\}\cup\ch(u)\}.
\]
We have \(S_u\subseteq L_u\), with equality exactly under the curvature
condition at \(u\). Indeed, a linear functional vanishing on \(S_u\)
satisfies \(a_u=\sum_{v\in\ch(u)}a_v g'_{vu}(t)\) for all \(t\).
Integrating or differentiating gives precisely the asserted equivalence.

Theorem~\ref{thm:mixtures} gives
\(\Tr S_u=QS_u=QL_u\). The unit-slope condition on row \(u\) and
\(e_u\in S_u\) give \(Q_{uu}=1\). For each \(v\in\ch(u)\),
the vector \(Qe_v\) lies in \(\Tr L_u\) and has \(v\)-entry one.
Thus every old arrow persists. If the competitor is curved, then
\(\dim\Tr L_u=\dim\Tr S_u=\dim L_u\), so no new arrow appears.
If no new arrow appears by hypothesis, the same dimensions give
\(\Tr S_u=\Tr L_u\), proving curvature.

Row \(v\) of \(N=Q-I\) annihilates \(L_u\) for every \(u\notin\pa(v)\),
including \(u=v\). This leaves only entries \(N_{vw}\) with \(w\)
and every parent of \(w\) in \(\pa(v)\), precisely \(w\prec v\).
Conversely, any such \(N\) gives a unit triangular \(Q\) in an order
extending \(\prec\). These row restrictions ensure unit slopes,
and \(QL_u\subseteq L_u\) since each \(v\) with \(w\prec v\)
has \(w\) and all parents of \(w\) as parents. Invertibility gives
equality, so the transformed system has the original graph and is
curved. This proves the bijection.

If both covariances are diagonal, the rows of \(Q\) are orthogonal
for the inner product with matrix \(\Omega\). The first is a standard
basis vector. Inducting along the triangular order, orthogonality to
each previous row forces the entries below the diagonal to vanish.
\end{proof}

\section{What fixing variables reveals}\label{sec:interventions}

An experiment with target \(J\subseteq V\) sets \(X_J=a\), retains
the free equations on \(F=V\setminus J\) and uses the marginal error
law on \(F\). Its data consist of the resulting joint laws for
\emph{all} settings \(a\in\R^J\). Count one target set as one
experiment. We require
\begin{equation}\label{eq:adm}
 \inf_x |\det (Dy(x))_{FF}|>0 ,
\end{equation}
with empty determinant one, and call such a target \emph{admissible}.
Replacing the rows in \(J\) by those of the identity and applying
Lemma~\ref{lem:secants} gives unique solutions, Lipschitz in the
settings and free errors. An experiment \emph{splits} \(u\to v\)
if \(u\in J\) and \(v\notin J\). The direction matters.

\begin{theorem}[A finite test for every setting]\label{thm:experiments}
Let two systems be related by \eqref{eq:mixture}, and let \(J\)
be admissible in the first. It is admissible in the second and gives
the same laws at every setting if and only if \(Q_{FJ}=0\).

For \(p=|J|\ge1\), suppose both systems admit \(J\). To test agreement
at every setting, it suffices to compare their laws at \(p+1\) settings
\begin{equation}\label{eq:settings}
        a,\qquad a+e_u\quad(u\in J),
\end{equation}
where \(a\in\R^J\) is arbitrary. If \(a\) is the restriction to \(J\)
of the zero of the residual map, only the \(p\) shifted settings are
needed. This zero is determined by the common passive law.

Both counts are sharp in the worst case, even for curved systems with
a single free variable. The first counts settings chosen in advance
of seeing any data. The second permits choosing the list after seeing
the passive law.
\end{theorem}

\begin{proof}
If \(Q_{FJ}=0\), then \(Q_{FF}\) is invertible by block triangularity.
Both the free equations and their errors transform by \(Q_{FF}\).
This proves the determinant bound and equality of laws.

For the converse, the cases \(J=\varnothing\) and \(F=\varnothing\)
are immediate. Assume that both systems admit \(J\) and that their
laws agree at the indicated settings. Take \(z\in\R^V\) with
\(z_J=a\), using the zero of \(y\) when the first setting is omitted.
The latter choice makes sense because all representatives of the
passive law have exactly the same zero by Theorem~\ref{thm:mixtures}.

At each observed setting \(s\), the equations on \(F\) form an
additive system in their own right. The fixed inputs change only
the intercepts, and \eqref{eq:adm} gives the determinant bound.
By Theorem~\ref{thm:mixtures} in dimension \(|F|\), there is a
matrix \(R_s\) with
\[
  [\Tr y(x)]_F=R_s [y(x)]_F\qquad(x_J=s).
\]
Differentiating in the free coordinates shows that \(R_s\) is the
same matrix \(R\) at every observed setting. Indeed the two free
Jacobian blocks are independent of \(s\) and invertible.

Let \(\Pi_F\) be coordinate restriction. The matrix
\(D=\Pi_F Q-R\Pi_F\) annihilates \(y(x)\) on each observed slice.
In particular it annihilates \(y(z)\), either by observation or
because \(y(z)=0\), and \(y(z+e_u)\) for every \(u\in J\).
For \(v\in F\) the increment \(y(z+e_v)-y(z)\) can be computed on
any observed slice, as it depends only on \(z_v\). It too lies in the
kernel of \(D\). Thus \(D\) kills every column of
\[
          \bigl[y(z+e_i)-y(z)\bigr]_{i\in V}.
\]
These columns are the averages in Lemma~\ref{lem:secants} on the
intervals \([z_i,z_i+1]\). The matrix is invertible, so \(D=0\)
and \(Q_{FJ}=0\).

\emph{Sharpness.}\label{par:sharp-settings}
Take \(p\) roots \(X_J=b+E_J\) and one child with residual
\(y_v=x_v-\sum_{u\in J}f_u(x_u)\), using any smooth nonlinear
functions vanishing at zero with bounded derivatives. Start with
identity error covariance. For a nonzero row \(h\in\R^{1\times p}\)
consider two systems obtained by replacing the child residual by
\[
               y_v\ \pm\ h(x_J-b)
\]
and applying the same row operations to the errors. Both systems
are curved, admit all targets and have the original passive law.
At setting \(s\) they give normal child laws with the same variance
\(1+\norm h^2\) and means differing by \(2h(s-b)\) up to sign.

For any list of \(p\) settings fixed in advance, choose \(b\) equal
to the first setting and take \(h\) orthogonal to the remaining
\(p-1\) differences from \(b\). For a list chosen from the passive law,
fix \(b=0\) and the original system before that choice. Every list
of \(p-1\) settings has a nonzero orthogonal \(h\). In each case the
two rivals agree throughout the list and differ elsewhere.
\end{proof}

\begin{corollary}\label{cor:predictions}
Fix a curved system, with arbitrary error covariance. Compare it to
curved competitors.
\begin{enumerate}
\item For an admissible \(J\) the passive law predicts its laws
among competitors admitting \(J\) if and only if \(J\) splits no
nested arrow.
\item For admissible targets \(\cT\), the competitors agreeing with the
fixed system on the passive and experimental laws are exactly its
transforms \(Q=I+N\) with \(N\) supported on nested arrows split by
no target in \(\cT\). Those entries range freely.
\item Suppose all targets are admissible. Let \(L\) count vertices
in a longest chain for \(\prec\). The minimum number of experiments
needed in addition to the passive law to identify the system is
\(\lceil\log_2 L\rceil\).
\end{enumerate}
\end{corollary}

\begin{proof}
Theorems~\ref{thm:nested} and~\ref{thm:experiments} prove (ii) and
the sufficient direction of (i). In particular, if two systems have
residuals \(Q_1 y_0\) and \(Q_2 y_0\) relative to a common passive
representative, the test is \((Q_2Q_1^{-1})_{FJ}=0\) for each target.

If \(J\) splits \(u\prec v\), take the competitor given by
\(Q=I+s e_v e_u\trans\). For sufficiently
small nonzero \(s\) it still admits \(J\), since the free determinant
changes by \(s\) times a bounded function by row multilinearity.
Theorem~\ref{thm:experiments} shows a difference for some setting.

For \(m\) experiments let \(c(u)\subseteq\{1,\ldots,m\}\) be the
indices of those targeting \(u\), its \emph{code}. A split occurs
exactly when \(c(u)\not\subseteq c(v)\). Along a chain all codes
must differ, so \(2^m\ge L\). Conversely order the \(2^m\) subsets
by decreasing size, breaking ties arbitrarily. Give each vertex the
subset whose index is the number of vertices in a longest chain
ending there. Every nested arrow goes from an earlier index to a
later one. Hence it is split, as required. This also covers \(L=1\).
\end{proof}

\subsection*{When the passive law does not determine the cost}

An admissible target in one system can be inadmissible in another
with the same passive law. We distinguish the minimum for a given
system from the minimum for one list of targets required to work
throughout its passive equivalence class. In both cases the experiments
must identify the system among all curved competitors, with unrestricted
positive definite error covariance.

\begin{theorem}[One passive law, many costs]\label{thm:one-law-cost}
For every \(d\ge1\) there is a passive law on \(2d\) variables for
which the only nested arrows are \(u_i\prec v_i\), \(1\le i\le d\).
The minimum number of additional admissible experiments takes every
value \(1,\ldots,d\) among curved systems with this law. The minimum
for one common list admissible and identifying in every such system
is \(d\).
\end{theorem}

\begin{proof}
We first give a way to control all target determinants simultaneously.
In linear cyclic models the relevant invertibility condition is
classical~\cite[Definition~6]{hy12}. See also Bongers et al.~\cite{bongers},
\href{https://arxiv.org/pdf/1611.06221#page=44}{Proposition C.3 of the extended version}.
Given a loopless graph, let \(B\) be any matrix supported on its arrows,
with \(\det(I-B)\ne0\). Take curved influences \(f_{vu}\) on that graph
with arbitrarily small slopes, as in Lemma~\ref{lem:realize} below. Put
\begin{equation}\label{eq:prescribe-slopes}
 g_{vu}(t)=f_{vu}(t)+\bigl(B_{vu}-f'_{vu}(0)\bigr)t .
\end{equation}
Adding linear functions preserves independence modulo affine functions
and hence every active arrow, even those with zero prescribed slope.
Now \(Dy(0)=I-B\) and \(Dy(x)\) stays uniformly as close to \(I-B\)
as desired. By continuity and finiteness we can keep each nonzero
principal minor at the origin bounded away from zero everywhere.
A minor vanishing at the origin already fails~\eqref{eq:adm}.
The same argument works simultaneously after any fixed finite list of
linear transformations of the residuals.

Use the arrows \(u_i\to v_i\), together with \(v_i\to u_j\) and
\(v_i\to v_j\) whenever \(i\ne j\). Each \(u_i\) has the other
heads as parents, and \(v_i\) has exactly those parents and \(u_i\).
Thus precisely the \(d\) paired arrows are nested.

In the order of all tails followed by all heads, choose any real
\(d\times d\) matrix \(G\) with diagonal one and set
\begin{equation}\label{eq:paired-minor}
 B=\begin{pmatrix}0&G-I\\ I&I-G\end{pmatrix},
 \qquad S(J)=\{i:u_i\in J,\ v_i\notin J\}.
\end{equation}
At the origin the target determinant is \(\det G_{S(J),S(J)}\).
Indeed, replacing targeted rows by identity rows gives
\[
 \begin{pmatrix}
 I & -D_u(G-I)\\
 -D_v & I+D_v(G-I)
 \end{pmatrix},
\]
where \(D_u,D_v\) mark the free tails and heads by diagonal ones.
The Schur complement of the first block is
\(I+D_v(I-D_u)(G-I)\), which retains the rows of \(G\) on \(S(J)\)
and identity rows elsewhere. In particular the passive determinant at
zero is one. By~\eqref{eq:prescribe-slopes} we can make a target
admissible exactly when this principal minor is nonzero.
Corollary~\ref{cor:predictions}(ii) then makes design equivalent to
covering the indices by sets with nonzero principal minor. Every such
set can be split by targeting just its tails.

Take \(G\) to have every entry one and start with identity error
covariance. For each nonempty \(A\subseteq\{1,\ldots,d\}\), add the
residual of \(u_i\) to the residual of \(v_i\) for each \(i\notin A\),
transforming the errors in the same way. Theorem~\ref{thm:nested}
preserves the passive law, curvature and graph. At the origin each
changed row becomes the identity row for \(v_i\). Thus the principal
minor for \(J\) now uses \(S(J)\cap A\). Taking the initial slopes of
\(f\) small enough for all these transformations gives
\begin{equation}\label{eq:target-within-law}
 J\text{ is admissible in the system indexed by }A
 \quad\Longleftrightarrow\quad |S(J)\cap A|\le1 .
\end{equation}
Every identifying list therefore has at least \(|A|\) members.
Target the tails outside \(A\) together with one tail in \(A\) at a
time. These \(|A|\) targets suffice.

Finally any common list must work when \(A\) contains all indices.
Conversely, use \(d\) experiments, each retaining just one head \(v_i\)
and fixing every other variable. The free determinant is always one
because there is no self input. The graph is common to the entire
curved class, so these experiments split every nested arrow in every
member of the class.
\end{proof}

\section{Partially specified error correlations}\label{sec:partial}

Let \(C\) be an undirected simple graph on \(V\). An error covariance
is allowed if its off-diagonal entries vanish outside \(C\). Entries
on edges may vanish too. Fix the original curved reactions, including
intercepts, and a family of admissible targets. Call identification
\emph{uniform} if for every allowed \(\Omega\), the passive and
experimental laws identify this system among \emph{all} curved
systems with allowed covariance admitting the same targets.
Competitors can change both reactions and covariance.

\begin{theorem}[Required splits]\label{thm:partial}
Uniform identification holds if and only if
\begin{equation}\label{eq:split}
 \text{each }u\prec v\text{ with }\{u,v\}\in C
 \text{ is split by some experiment.}
\end{equation}
For each fixed diagonal true covariance, the same condition is
necessary and sufficient when competitors may use all edges of \(C\).
\end{theorem}

\begin{proof}
Take two systems giving the same data. In an order extending \(\prec\),
consider row \(v\) of \(Q=I+N\), assuming all previous rows are
unchanged. Let \(S\) be all unsplit predecessors of \(v\). By
Corollary~\ref{cor:predictions} the only possible off-diagonal entries
in that row are \(N_{vS}\). Condition~\eqref{eq:split} gives
\(\Omega_{vS}=\Tr\Omega_{vS}=0\). Since all rows in \(S\) are
unchanged, \eqref{eq:mixture} gives
\[
 0=\Tr\Omega_{vS}=\Omega_{vS}+N_{vS}\Omega_{SS}.
\]
Positive definiteness forces \(N_{vS}=0\). Induction proves sufficiency.

Conversely, let \(u\prec v\) be an unsplit arrow on an allowed pair.
For any diagonal \(\Omega\), using \(I+s e_v e_u\trans\) with
\(s\ne0\) changes only the pair \(uv\) off the diagonal of the
covariance. The result is allowed and all data still agree by
Corollary~\ref{cor:predictions}.
\end{proof}

\begin{example}\label{ex:cov}
Pointwise identification can require fewer splits. Take the sole
arrow \(1\to2\) with a nonlinear response and allow the two error
pairs \(12,13\). The residual of \(2\) can only gain a multiple \(s\)
of the residual of \(1\). The forbidden covariance now requires
\(0=\Tr\Omega_{23}=s\Omega_{13}\). Whenever \(\Omega_{13}\ne0\)
the passive law suffices.
\end{example}

\paragraph{Connection with linear mixed graphs.}
The uniform part also follows from a classical theorem once the
nonlinear ambiguity has been computed. The unsplit relation is the
intersection of \(\prec\) with \(c(u)\subseteq c(v)\), hence transitive.
The unit triangular matrices supported on it form a group, by
multiplication and the finite geometric series for inversion. Regard
them as equation matrices \(P\) in an auxiliary acyclic linear model
\(PZ=E\) with covariance graph \(C\). Equality of the two covariances
of \(Z\) is equivalent to \(\Tr\Omega=Q\Omega Q\trans\) with
\(Q=\Tr P P^{-1}\), and every such \(Q\) occurs by taking \(P=I\).
Global injectivity of that covariance parametrization is therefore
equivalent to the uniform question here.

Drton, Foygel and Sullivant~\cite[Theorem 2]{dfs} characterize failure
of injectivity for acyclic mixed graphs by a subgraph on at least two
vertices with a converging directed arborescence and a connected
bidirected part. In the transitive relation every other vertex of that
subgraph points directly to the root. The root has a bidirected neighbor
there, so the obstruction already occurs on a single pair. Conversely
such a pair is an obstruction. This recovers \eqref{eq:split}.
The row proof above also places witnesses at every diagonal covariance
of the given nonlinear system.

\subsection{Which design problems occur?}

A directed cut given by \(J\) contains exactly the arrows from \(J\)
to its complement. Covering the arrows in \eqref{eq:split} by cuts
is a classical problem. For graph separating systems and their
connection to experimental design see
Hyttinen, Eberhardt and Hoyer~\cite[Sections 4 and 6]{hy13},
who discuss Cai~\cite{cai}. Related formulations include arc colorings
and directed cuts~\cite{harner,alon,krone}. In our model the required
arrows always form an acyclic digraph. Despite the transitivity of the
original nested relation, there is no further restriction.

\begin{lemma}[Realizing the active graph]\label{lem:realize}
Every finite loopless digraph is the active graph of curved reactions
with arbitrarily small slope bound and all targets admissible.
\end{lemma}

\begin{proof}
For each receiver \(v\) choose a nonzero smooth bump \(\phi_v\)
with compact support inside an interval to the right of \(1\), with
these intervals pairwise disjoint. Put \(g_{vu}=\epsilon\phi_v\)
on the arrows and zero elsewhere, and use zero intercepts. A combination
of the outgoing functions that is affine vanishes at \(0,1\), hence
vanishes identically. Evaluating on each support separately forces all
coefficients to vanish. As \(\epsilon\downarrow0\) all Jacobians
approach the identity uniformly. There are finitely many principal
determinants, so all are bounded below by \(1/2\) for small enough
\(\epsilon>0\). One can even keep every absolute row sum of \(Dg\)
below one.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,
  vertex/.style={draw,fill=white,circle,inner sep=0pt,minimum size=6.1mm},
  edge/.style={-{Stealth[length=2.1mm,width=1.45mm]},semithick},
  substrate/.style={edge,draw=black!58},
  selected/.style={edge,draw=blue!55!black,thick},
  title/.style={font=\small},
  note/.style={font=\footnotesize}
]
\begin{scope}
\node[title] at (0,1.66) {Active arrows};
\node[vertex] (a) at (-1.72,0) {\(a\)};
\node[vertex] (b) at (1.72,0) {\(b\)};
\node[vertex] (i) at (-0.98,1.02) {\(1\)};
\node[vertex] (j) at (0,-0.10) {\(2\)};
\node[vertex] (k) at (0.98,1.02) {\(3\)};
\draw[substrate] (a) -- (i);
\draw[substrate] (a) -- (j);
\draw[substrate] (a) to[bend left=1] (k);
\draw[substrate] (i) to[bend left=1] (b);
\draw[substrate] (j) -- (b);
\draw[substrate] (k) -- (b);
\draw[substrate] (b) to[bend left=42] (a);
\draw[edge] (i) -- (j);
\draw[edge] (i) -- (k);
\draw[edge] (j) -- (k);
\end{scope}
\foreach \shift/\desc in {4.60/Two experiments,8.15/One experiment}{
  \begin{scope}[xshift=\shift cm]
  \node[title] at (0,1.66) {\desc};
  \node[vertex] (u) at (-0.98,1.02) {\(1\)};
  \node[vertex] (v) at (0,-0.10) {\(2\)};
  \node[vertex] (w) at (0.98,1.02) {\(3\)};
  \draw[selected] (v) -- (w);
  \ifdim\shift pt<6pt
    \draw[selected] (u) -- (v);
    \node[note] at (0,-.86) {Set \(\{1\}\), then \(\{2\}\)};
  \else
    \draw[selected] (u) -- (w);
    \node[note] at (0,-.86) {Set \(\{1,2\}\)};
  \fi
  \end{scope}
}
\end{tikzpicture}
\caption{One strongly connected graph and two choices of allowed
covariance pairs. The dark arrows on the left are precisely the
nested arrows. The other panels retain the nested arrows whose ends
may share noise. A single experiment cannot set vertex \(2\) and leave
it free at the same time.}
\label{fig:cuts}
\end{figure}

\begin{theorem}[Realizing directed cuts]\label{thm:cuts}
On any nonempty linearly ordered set of \(n\) vertices, there is one
fixed strongly connected curved system of reactions on these vertices
and two additional vertices, admitting every target, with the following
property. For any digraph \(D\) with all arrows forward on the original
vertices, allow as error pairs just the unordered pairs underlying
\(D\). An indexed family of targets identifies uniformly exactly when
its restrictions to the original vertices give a directed cut cover
of \(D\). In particular the two minimum sizes agree.
\end{theorem}

\begin{proof}
Use every forward arrow on the original vertices. Add \(a\to i\)
and \(i\to b\) for each original \(i\), and \(b\to a\). This graph
is strongly connected. Each original vertex has \(a\) and all earlier
vertices as parents, so all forward arrows are nested. None of the
added arrows is nested. Indeed \(b\) is missing from the parents of
each \(i\), \(a\) is missing from those of \(b\), and \(a\) has no
original parent. Apply Lemma~\ref{lem:realize} once to this graph.
The required splits of Theorem~\ref{thm:partial} are exactly the
cuts needed for \(D\). Restricting targets or extending them without
\(a,b\) preserves coverage. Figure~\ref{fig:cuts} illustrates how
the covariance graph alone can change the minimum.
\end{proof}

\paragraph{Computational consequence.}\label{par:complexity}
For each fixed \(k\ge3\), deciding whether \(k\) experiments suffice
for uniform identification is NP-complete on graph input, even for the
strongly connected graphs just used. Here the input is the active graph
and \(C\), with all targets admissible by assumption. The \(k\) target
subsets are a polynomial certificate by \eqref{eq:split}. For hardness,
Krone~\cite[Theorem 3.2]{krone} proves NP-completeness of the directed
\(k\)-cut cover decision problem even on a restricted family of
acyclic digraphs. In his theorem take as the fixed target of the
homomorphism the transitive tournament on \(2^k+1\) vertices. It needs
more than \(k\) cuts by the distinct-code argument, and every digraph
mapping to it is acyclic. Topologically order the input digraph and apply
Theorem~\ref{thm:cuts}. Both graph constructions take polynomial time.
This conclusion concerns the discrete design problem given the graphs.
It says nothing about the cost of estimating a graph from data.

\section{Two equations under a weaker bound}\label{sec:pair}

Return to \(X=f(Y)+E_1,\ Y=g(X)+E_2\) with centered jointly normal
errors of positive definite covariance \(\Omega\). The \(C^1\)
functions now absorb the intercepts. Replace all derivative bounds by
\begin{equation}\label{eq:pair-gap}
 0<c\le |1-f'(y)g'(x)|\le C<\infty\qquad(x,y\in\R).
\end{equation}
Allow the competitor its own constants. For fixed errors the derivative
of \(y\mapsto y-g(f(y)+E_1)\) has constant sign and magnitude at
least \(c\). This map takes the value \(E_2\) exactly once. The
residual map is therefore still a global \(C^1\) diffeomorphism.

\begin{theorem}[Two responses]\label{thm:pair}
The systems with the same passive law have the following description.
\begin{enumerate}
\item If neither function is affine, the system is unique.
\item If \(f\) is non-affine and \(g(x)=mx+d\), there is exactly
one competitor for each \(h\) with \(1+hm\ne0\). It is given by
\begin{equation}\label{eq:shear}
 \Tr f(y)=(1+hm)f(y)-h(y-d),\quad \Tr g=g,\quad
 \Tr\Omega=Q_h\Omega Q_h\trans,\quad
 Q_h=\begin{pmatrix}1+hm&h\\0&1\end{pmatrix}.
\end{equation}
The analogous assertion holds with the roles reversed.
\item If both functions are affine, so are both in every competitor.
Every pair of slopes with product different from one occurs exactly once.
\end{enumerate}
The passive law determines the laws of \(X\) for all settings of \(Y\)
exactly when \(g\) is non-affine. Otherwise, for fixed distinct settings
\(s,t\), every real number except possibly one occurs as the difference
of the two intervention means.
\end{theorem}

\begin{proof}
First suppose both systems have bounded slopes.
Theorem~\ref{thm:mixtures} gives
\[
 Q_{11}-Q_{12}g'(x)=1,\qquad Q_{22}-Q_{21}f'(y)=1 .
\]
Thus a non-affine \(g\) fixes the first row, and a non-affine \(f\)
fixes the second. If just \(f\) is non-affine, the remaining choices
are exactly \(Q_h\), and multiplying the residuals gives
\eqref{eq:shear}. Each choice preserves \eqref{eq:pair-gap} with
bounds scaled by \(|1+hm|\). If both functions are affine, all
transformed functions are affine. Conversely, for any slopes \(p,q\)
with \(pq\ne1\), center the observed Gaussian pair and apply
\(\left(\begin{smallmatrix}1&-p\\-q&1\end{smallmatrix}\right)\)
to obtain the required errors. Their covariance and the intercepts
are forced.

It remains to check that no other equivalences can arise from
unbounded slopes. By relabelling the systems and variables, suppose
\(f'\) is unbounded. Then \eqref{eq:pair-gap} forces \(g=d\) constant.
If both slopes in the competitor are bounded, choose \(T_j\to+\infty\)
with \(\Tr g(T_j)/T_j\to m'\). Take the mixed difference in
\eqref{eq:log} between \(x=0,T_j\) and \(y=0,s\) and divide by
\(2T_j\). With \(K=\Omega^{-1}\) this gives
\begin{equation}\label{eq:pair-cross}
 (1,0)K\binom{f(0)-f(s)}s
   =(1,-m')\Tr K\binom{\Tr f(0)-\Tr f(s)}s .
\end{equation}
Its left side has unbounded derivative since \(K_{11}>0\), whereas
the right derivative is bounded. If \(\Tr g'\) is unbounded,
\(\Tr f\) is constant. Both Jacobian determinants are now one, and
the same mixed difference between \(x=0,1\) gives
\eqref{eq:pair-cross} exactly with \(m'=\Tr g(1)-\Tr g(0)\).
This too is impossible.

Thus \(\Tr f'\) is unbounded and \(\Tr g\) constant. The marginal
of \(Y\) gives the common constant \(d\) and variance \(\Omega_{22}\).
Write \(\lambda=\Omega_{12}/\Omega_{22}\). The conditional law of
\(X\) given \(Y=y\) has mean \(f(y)+\lambda(y-d)\) and variance
\(\Omega_{11}-\lambda^2\Omega_{22}\). Both expressions agree with
their tilded versions everywhere by continuity and full support.
This gives exactly \eqref{eq:shear} for \(m=0\) and
\(h=\Tr\lambda-\lambda\). The relation is reversible since
\(Q_h^{-1}=Q_{-h}\) for \(m=0\).

Finally setting \(Y=t\) gives \(\cN(f(t),\Omega_{11})\), fixed
whenever \(g\) is non-affine. In case (ii) the coefficient of \(h\)
in \(\Tr f(t)-\Tr f(s)\) is \(m(f(t)-f(s))-(t-s)\), which cannot
vanish since \(y-mf(y)\) is strictly monotone. At most one value
of \(h\) is excluded. In case (iii) take \(q=0\) and vary \(p\).
\end{proof}

\begin{corollary}[Independent errors]\label{cor:independent}
If both systems have diagonal covariance, one non-affine response
suffices for uniqueness. In the affine case let
\(a=\operatorname{Var}X,\ b=\operatorname{Var}Y,\ r=\operatorname{Cov}(X,Y)\).
The slope \(q\) of \(g\) occurs exactly when \(b-qr\ne0\), and then
determines the entire system.
\end{corollary}

\begin{proof}
In \eqref{eq:shear} the new cross covariance is \(h\Omega_{22}\),
so \(h=0\). In the affine case the two residuals are independent
exactly when their covariance vanishes, or \(p(b-qr)=r-qa\).
If \(b=qr\), positive definiteness precludes \(r=qa\). Otherwise
\(p\) is unique and
\(1-pq=\operatorname{Var}(Y-qX)/(b-qr)\ne0\).
\end{proof}

\section{Linear reactions with unknown arrows}\label{sec:linear}

For comparison take \(X=BX+E\), where \(B\) has zero diagonal and
\(P=I-B\) is invertible. The active graph is unrestricted.
Assume \(E\) has finite positive definite covariance \(\Omega\)
allowed by \(C\). An experiment setting \(J\) is admissible if
\(P_{FF}\) is invertible. As before \(c(u)\) is the code of \(u\).

Pair separation for experiment design has a long history in acyclic
discovery~\cite{egs,e07}. For linear systems with unrestricted
confounding the ordered-pair condition is classical
\cite[Theorem 1]{eb}, \cite[Theorems 12 and 15, Lemmas 13--14]{hy12}.
Those works address linear feedback with randomized interventions
and their own solvability conditions. H\"utter and Rigollet
\cite[Section 2]{hr} study estimation under additional assumptions
including unit error variances. Here we need invertibility for the
passive system and the given experiments, allow arbitrary variances
and impose only the specified covariance zeros. The row argument
uses the residuals of already recovered equations as instruments.
For that principle in simultaneous equations see
Hausman and Taylor~\cite{ht} and Hausman, Newey and Taylor~\cite{hnt}.
The half-trek criterion~\cite[Theorem 1]{fdd} uses related sequential recovery
for generic identification with a given graph.

\begin{theorem}[Linear comparison]\label{thm:linear}
Passive covariance and changes of experimental means with the settings
determine \(B,\Omega\) uniformly over systems admitting the experiments
if and only if
\begin{enumerate}
\item all codes are distinct, and
\item for every edge \(\{u,v\}\) of \(C\), the codes \(c(u),c(v)\)
are incomparable under inclusion.
\end{enumerate}
Under these conditions full passive and experimental laws determine
\(B\) and the error law, even for non-Gaussian errors. Otherwise two
Gaussian systems can agree in all these laws yet disagree, for some
pair \(u\ne v\), on whether varying the setting of \(u\) alone changes
the mean of \(X_v\).
\end{theorem}

\begin{proof}
Let \(Q=\Tr P P^{-1}\). Equality of passive covariances gives
\(\Tr\Omega=Q\Omega Q\trans\). The vectors of experimental mean
changes when settings vary range exactly over
\(\{z:[Pz]_F=0\}\), since the setting changes \(z_J\) uniquely
determine \(z_F\). Equal experimental responses imply \(Q_{FJ}=0\)
by taking \(z=P^{-1}e_u\) for each \(u\in J\).
Thus \(Q_{vu}\ne0\) implies \(c(u)\subseteq c(v)\). Order the
vertices by increasing code size.

By (i), all off-diagonal entries use strict inclusion. By (ii), both
noise covariances vanish on such pairs. The row induction in
Theorem~\ref{thm:partial} applies again. Indeed for all earlier
comparable indices \(S\) we have
\(0=\Tr\Omega_{vS}=Q_{vS}\Omega_{SS}\), since
\(Q_{vv}\Omega_{vS}=0\). Thus \(Q_{vS}=0\), and now
\(1=\Tr P_{vv}=Q_{vv}P_{vv}\) gives \(Q_{vv}=1\).
Hence \(Q=I\). Full laws give the required covariances and changes of
means irrespective of Gaussianity. Applying \(P\) to the observed
vector then recovers the joint error law.

For necessity take \(X_u=E_u,\ X_v=X_u+E_v\) with independent standard
Gaussian errors and independent isolated variables elsewhere. The
passive covariance on \(u,v\) is
\(\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)\).
If the two codes coincide, reverse the regression, taking \(X_v\)
exogenous of variance \(2\) and \(X_u=X_v/2+E'_u\) with independent
noise of variance \(1/2\). Every experiment sets both or neither.
If an allowed pair has \(c(u)\subseteq c(v)\), instead remove the
arrow and let the errors themselves have the displayed covariance.
The only additional case sets \(v\) while leaving \(u\) free, and
then \(X_u\) retains its standard normal law. In both constructions
setting \(u\) alone to \(t\) makes the mean of \(X_v\) equal to \(t\)
in the original system and zero in the rival.
\end{proof}

The classical separating-system counts apply~\cite[Section 4]{hy13}.
For the distinct-code formulation see also R\'enyi~\cite{renyi}.
For \(C\) empty, distinct codes require and suffice with
\(\lceil\log_2 n\rceil\) experiments. For \(C\) complete, the least
number \(m\) satisfies \(\binom{m}{\lfloor m/2\rfloor}\ge n\) by
Sperner's theorem~\cite{sperner}. These are optimal uniform design
counts over systems for which the chosen experiments are admissible.

\section{When every observation comes from a trial}\label{sec:random}

Suppose no passive law is supplied. Each trial on \(J\) assigns
independent standard normal values \(Z_J\) to the targets,
independently of the free errors. Observe the joint law, including
\(Z_J\), in the curved model, and just its covariance in the linear
model. One trial now means one randomized distribution. The empty
target is allowed and counts as one trial. Every target in the
design must be admissible in each system under comparison.

Say a variance is \emph{covered} if the variable is free in some
trial, and a covariance is covered if the two variables are free in
some common trial. For example, with three variables and targets
\(\{1\},\{2\}\), every variance is covered, all codes differ, and
the first two variables are split both ways. Yet no observation
depends on \(\Omega_{12}\). If this is the only allowed covariance,
the trials determine all linear equations while leaving that one
parameter unresolved.

\begin{lemma}[Combining trials]\label{lem:combine}
Suppose each variance is covered. Write \(y(x)=Px\) in the linear
case. In either model, equality of the trial data is equivalent to
the existence of a single invertible matrix \(Q\) with
\begin{equation}\label{eq:combine}
 \Tr y=Qy,\qquad Q_{FJ}=0,\qquad
 \Tr\Omega_{FF}=(Q\Omega Q\trans)_{FF}
 \quad\text{for every trial }J .
\end{equation}
The matrix is unique.
\end{lemma}

\begin{proof}
For trial \(J\), replace the targeted rows of \(y\) by \(x_J\) to
obtain \(y^J\). The residual covariance \(\Omega^J\) then has blocks
\(I_J\) and \(\Omega_{FF}\), with zero cross block. In the curved
model \(y^J\) is a valid additive system by \eqref{eq:adm}.
By Theorem~\ref{thm:mixtures} there is a matrix \(M^J\) with
\[
 \Tr y^J=M^J y^J,\qquad
 \Tr\Omega^J=M^J\Omega^J(M^J)\trans .
\]
For linear equations use \(M^J=\Tr P^J(P^J)^{-1}\), where \(P^J\)
is the equation matrix after targeting \(J\). The same covariance
identity follows immediately from the observed covariance.

The targeted rows of \(M^J\) are identity rows by surjectivity of
\(y^J\). Since the two covariances both have zero cross block and
identity target block, \(M^J_{FJ}=0\). Thus for each free \(v\),
the row \(M^J_{v\cdot}\) expresses \([\Tr y(x)]_v\) in terms of
the original residuals for every \(x\). This representation is
unique by surjectivity of \(y\). Rows for the same variable therefore
agree across all trials in which it is free. Every variable appears
in this way. Combining the rows gives \(Q\) with \eqref{eq:combine},
invertible since \(\Tr y\) is onto. Conversely the identity on \(J\)
and \(Q_{FF}\) on \(F\) transform both the trial residuals and their
covariances as required, proving equality of the data.
\end{proof}

\begin{theorem}[Recovery from trials alone]\label{thm:random}
The trials identify the equations and the error covariance uniformly
if and only if every variance and every covariance allowed by \(C\)
is covered, and the following separation condition holds.
\begin{enumerate}
\item For fixed curved reactions, split the arrows in \eqref{eq:split}.
\item For linear systems with unrestricted arrows, use the two code
conditions of Theorem~\ref{thm:linear}.
\end{enumerate}
Under the corresponding separation condition and coverage of the
variances alone, the equations and every covered covariance are
determined.
\end{theorem}

\begin{proof}
Assume variance coverage. In \eqref{eq:combine}, pretend the rival
has covariance \(Q\Omega Q\trans\) everywhere. This is positive
definite and satisfies the zero restrictions of the enlarged graph
\(C'\) obtained by allowing every pair never free together.
Every added pair is automatically split both ways. Indeed, each time
one member is free the other must be set, and each member is free
somewhere.

With the modified covariance the two systems now agree passively,
by Theorem~\ref{thm:mixtures} in the curved case and by direct
covariance transformation in the linear case. They also agree on
the original fixed-setting experimental laws in the curved case by
Theorem~\ref{thm:experiments}. In the linear case their changes in
mean agree because \(Q_{FJ}=0\) preserves the subspace of changes
\(\{z:[Pz]_F=0\}\). Theorem~\ref{thm:partial} or
Theorem~\ref{thm:linear} applied with \(C'\) therefore identifies the
equations. This forces \(Q=I\), so all covered covariances agree.
When every allowed covariance is covered, the rest vanish in both
systems by the original restriction \(C\).

For necessity, a missed split has the same counterexample as in
Theorem~\ref{thm:partial} or~\ref{thm:linear}. These Gaussian
competitors agree at all settings and hence also under randomization.
For a missing variance or allowed covariance, start at \(\Omega=I\)
and perturb just that entry, with its transpose in the off-diagonal
case. A small perturbation keeps the matrix positive definite and
changes no trial.
\end{proof}

For full confounding, the need for joint observation of error pairs
in linear systems is the covariance condition of Hyttinen, Eberhardt
and Hoyer~\cite[Definition 11 and Corollary 16]{hy12}. Here the same
principle combines with specified zeros and a directed test on the
ambiguity of nonlinear equations.

\subsection{Known unit variances}

H\"utter and Rigollet~\cite[Section 2, discussion of A2]{hr}
point out that necessity arguments allowing general error covariance
do not establish the need to split every ordered pair under known
unit noise. In their Gaussian model, the following criterion is sharp
even with their sparsity and norm bounds.

\begin{theorem}[Unit noise]\label{thm:unit}
Take the linear trial model with \(n\ge2\) and known \(\Omega=I\).
Uniform recovery of \(B\) holds exactly when the codes are distinct
and no vertex is targeted in every trial. If the condition fails,
two distinct competitors exist with at most one nonzero coefficient
per row and Euclidean operator norm at most \(1/2\).
The minimum number of trials is \(\lceil\log_2(n+1)\rceil\).
The same minimum holds with unknown positive diagonal covariance
when the covariance too must be identified.
\end{theorem}

\begin{proof}
Sufficiency follows from Theorem~\ref{thm:random} with \(C\) empty.
If a vertex is never free, adding one arrow of coefficient \(1/2\)
into its equation in the zero system has no effect on the data.
If two codes agree, consider on those two labels
\[
 B_+=\begin{pmatrix}0&1/2\\-1/2&0\end{pmatrix},
 \qquad B_-=-B_+ ,
\]
with zeros elsewhere. In every trial the two labels are either
both set or both free. In the latter case the precision matrix on
the pair is \((I-B_\pm)\trans(I-B_\pm)=\tfrac54 I\) for either
choice. Both examples meet the stated bounds and admit every target.

With \(m\) trials, each code must be a proper subset of the index
set. Thus \(2^m-1\) distinct codes are available, and every assignment
of distinct proper subsets works. The same criterion applies with
unknown diagonal covariance by Theorem~\ref{thm:random}.
\end{proof}

Fix A1 and A3 of~\cite{hr} and vary their design assumption A2.
The allowed row sparsity is at least one and the norm bound is
at least \(1/2\), so both witnesses are available throughout that
parameter range. This concerns identifiability from exact trial
laws. Estimation rates can depend on how often informative pairs
occur together in the design.

\clearpage
\section*{Formal scope and provenance}

Lean~4 proofs cover residual equivalence, the curved classification,
the sharp \(p+1\) versus \(p\) finite-setting tests
(Theorem~\ref{thm:experiments}), the predictions and counts,
the single passive law attaining every cost \(1,\ldots,d\) together
with principal-minor realization (Theorem~\ref{thm:one-law-cost}),
the partial-confounding test including each diagonal starting
covariance, the graph and cut realizations, the two-variable and
linear comparisons, and the randomized trial criteria, including the
sparse witnesses and independent-noise count. The trial model replaces targeted residuals
and covariance blocks. Lean states the nonlinear equivalence of
Lemma~\ref{lem:combine} directly. The linear argument combines the trial
covariance identity with the same row construction. For residual
equivalence Lean uses interval averages and scalar comparison estimates.
The paper uses a quadratic penalty at extrema, convex hulls of limiting
columns and an integrating factor. The two-variable proofs also differ.
The external complexity theorem and the NP-completeness consequence,
the explanatory examples, and the comparison with earlier work are
outside the formal claims.

Substantial parts of the research, proofs, formalization and writing
were developed with Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon under the
author's direction, including the Lean~4 formalization and the
analytic presentation.

\end{document}